\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=15pt,headsep=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,fancyhdr}
\definecolor{ink}{RGB}{22,50,78}
\definecolor{sea}{RGB}{5,102,96}
\usepackage[colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea]{hyperref}
\newcommand{\Z}{\mathbf Z}\newcommand{\F}{\mathbf F}
\newcommand{\Om}{\Omega}\newcommand{\La}{\Lambda}
\newcommand{\cok}{\operatorname{coker}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newtheorem{thm}{Theorem}[section]\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}

\begin{document}
\noindent{\small\bfseries\color{sea}NONCOMMUTATIVE IWASAWA THEORY}
\par\vspace{9pt}
\noindent{\LARGE\bfseries\color{ink}Arbitrary leading coefficients with a fixed\\[3pt] Iwasawa characteristic element}
\par\vspace{6pt}
\noindent{\large requirebuzz \enspace / \enspace Congruence layers and generic fibres}
\par\vspace{10pt}
\noindent
For a single six-dimensional uniform group we construct cyclic modules with the same
localized $K_1$ class and the same determinants on every finite-image representation.
At every sufficiently large level the leading normalized modular coinvariant
dimensions can follow \emph{any} sequence in a fixed nondegenerate interval, with
error at most $p^{-n}$. The modules can be pairwise orthogonal after passing to the
fraction field in five variables. Finitely presented pro-$p$ groups exhibit this freedom at any
chosen elementary-divisor layer of their abelianizations. A separate final section
records conditional consequences for class groups of function fields.

\section{The assertions}
Fix any prime $p$. Put $b=p$ for $p$ odd and $b=4$ for $p=2$. Set
\[
 H=\langle u_1,u_2,h_1,h_2,z\rangle\simeq\Z_p^5,\qquad
 G=H\rtimes\langle\gamma\rangle,\quad\langle\gamma\rangle\simeq\Z_p.
\]
Conjugation by $\gamma$ induces $\sigma(u_i)=u_i h_i^b$ and fixes $h_1,h_2,z$.
This torsion-free group of class two is powerful, hence uniform.
For $q=p^n$, $G_n=G^{q}=H^q\rtimes\langle\gamma^q\rangle$ has index $q^6$.
Indeed $q$ divides $b\binom q2$, and taking powers of individual generators
gives the reverse inclusion. Write
\[
 R=\Z_p[[H]],\qquad S=\F_p[[H]],\qquad
 \La=\Z_p[[G]],\qquad\Om=\F_p[[G]].
\]
Throughout, maps on free left modules act by multiplication on the right when
written as scalars. Fix $a=1+p$. Let $d$ vary in the augmentation-one units
of $\Z_p[[u_1,u_2,h_1]]$, where these variables denote group elements.
Put $\delta=d\bmod p$ and set
\[
 B_d=d(\gamma-a)d^{-1}(\gamma-az),\quad
 L_d=\La/\La B_d,\quad M_\delta=L_d/pL_d .
\]
The first $d$ in $B_d$ normalizes determinants and has no effect on the left ideal.
Write $m_n(\delta)=\dim_{\F_p}(M_\delta)_{G_n}$ and $D_n=2q^5-m_n$.
\begin{thm}\label{main}
Put $\tau=1/(65536b)$ and $I_p=[\tau,9\tau/8]$.
There exists $n_0(p)$ such that for every sequence of real numbers
$t_n\in I_p$ for all $n\ge n_0$, one unit $d$ satisfies
\[
           |D_n(\delta)-t_n p^{5n}|\le p^{4n}\qquad(n\ge n_0).
\]
Always $0\le D_n\le q^5$. For $d=1$ one has $D_n\le q^4$.
The $M_\delta$ have codimension one. For choices of $d$ with nonconvergent
$t_n$ even a real leading constant in Theorem 2.3 of \cite{CE} is impossible.
\end{thm}
\begin{thm}\label{det}
The $L_d$ are free of rank two over $R$. In every ring receiving $\La$ in
which $\gamma-a,\gamma-az$ become units, all $B_d$ give the same $K_1$ class.
In particular this holds at the canonical localization for $H$ and in the
skew field of fractions. Every finite-image characteristic-zero representation
gives the same nonzero determinant for all $d$.

There is a continuum of choices with the following simultaneous properties.
\begin{enumerate}
\item Each $D_n/q^5$ has a nondegenerate interval of accumulation points. Both
$\sum D_n T^n$ and $\sum m_n T^n$ have natural boundary $|T|=p^{-5}$.
\item For any two different members $d,e$ there is no nonzero
$\operatorname{Frac}(R)$-linear map $L_d\otimes_R\operatorname{Frac}(R)
\to L_e\otimes_R\operatorname{Frac}(R)$ commuting with $\gamma$.
In particular they are distinct modulo pseudo-null modules, with the $G$-action fixed.
\end{enumerate}
\end{thm}
The comparison in the second assertion uses the group identified as above.
We make no identification modulo automorphisms of $G$.
In Section~\ref{arith} the same $B_d$ give a conditional arithmetic result
with valuations $q^6+2(n+2)q^5$ for $p=2$ and $n\ge1$.
The algebraic theorems do not use that realization.

\paragraph{Relation with earlier work.}
Theorem 2.3 on p.~358 of \cite{CE} asserts an asymptotic with a rational
leading constant and an error smaller by one power of $q$ for finitely generated
modules. The earlier example \cite{old} has a leading constant, with a
logarithmic loss in the error estimate. The present modules contradict existence
of that constant itself. They are consistent with the two-sided bounds of
\cite[Proposition 2.18 and Remark 2.19]{EP}, since $q^5\le m_n\le 2q^5$.
The group admits the usual matrix filtration:
take the direct sum of the three matrices
\[
 \begin{pmatrix}1&bt&by_i\\0&1&bx_i\\0&0&1\end{pmatrix}
 \quad(i=1,2),\qquad
 \begin{pmatrix}1&bv\\0&1\end{pmatrix}.
\]
The coordinates for
$u_i,h_i,z,\gamma$ are $x_i,y_i,v,t$ respectively. Their level
$n+v_p(b)$ is $G_n$. This paper does not realize the nonconvergent
series by a discrete three-manifold or concern injectivity in Conjecture 1.2 of \cite{CE}.
The scalar relation and interpolation below are a development of the common
construction in the companion note \cite{growth}. Both proofs are included so
that the arithmetic application has no dependence on that note.

\section{The relation and the finite calculation}
The module $L_d$ has the equivalent two-generator presentation
\[
 \gamma e_1=a e_1,\qquad\gamma e_2=d e_1+az e_2 .
\]
Eliminate $e_1$ using the unit $d$. Conversely the two assignments on $R^2$
define an invertible $\sigma$-semilinear action of $\gamma$ which is continuous
as an action of $\Z_p$. In fact modulo $p^j,H^{p^k}-1$, $\sigma$ has $p$-power
order and the matrix modulo the maximal ideal is unipotent. The kernel of
reduction of the linear group over a finite local ring of residue characteristic
$p$ is a $p$-group by the ideal filtration. The actions on these finite quotients
therefore extend compatibly. The span of the two generators over $R$ in the
presented module is compact, stable under $\gamma^{\pm1}$ and dense. Mapping
to $R^2$ with the displayed action proves freeness. The same argument for
one generator treats both linear factors. This shows in particular that they
belong to the canonical set of elements whose left cyclic quotient is
finitely generated over $R$.

For completeness, $\Om$ is a domain. In the filtration by total degree in
the six ordered generator differences its graded ring is polynomial:
the ordered monomials of exponents below $q$ give a basis at layer $n$ by the
triangular change from ordered group elements. Reordering two adjacent
differences changes the result by terms of degree at least $b>2$ because
$h_i^b-1=(h_i-1)^b$. This proves the assertion by truncation
(the finite augmentation ideals are nilpotent). Reduction modulo $p$ and
$p$-adic separation give the same domain assertion for $\La$.
Right multiplication by $\overline B_d$ gives a length-one free resolution,
and dualizing gives zero $\Hom$ and nonzero $\Ext^1$ since $\overline B_d$
has zero augmentation. Thus the codimension is one.
The $K_1$ assertion follows from $[B_d]=[d]+[\gamma-a]-[d]+[\gamma-az]$ in additive notation for the abelian group $K_1$.
For finite-image representations both linear factors are invertible since
$a^{-1}$ is not a root of unity. The argument also works for $p B_d$
whenever $p$ is inverted.

Set $S_n=\F_p[H/H^q]$, and expand $\delta$ there as
$\sum_w\delta_w u^w$ with coefficients in $\F_p[\langle h_1\rangle/\langle h_1^q\rangle]$, $w\in(\Z/q)^2$, where $u^w=u_1^{w_1}u_2^{w_2}$.
After taking $H^q$-coinvariants, $\gamma^q-1$ has a single possible
nonzero entry. Iterating the upper triangular action gives that entry as
\begin{equation}\label{norm}
 C_n=z^{-1}\sum_w\delta_w u^w N(z^{-1}T_w),\quad
 T_w=h_1^{bw_1}h_2^{bw_2},\qquad N(X)=\sum_{j=0}^{q-1}X^j .
\end{equation}
Indeed $\sigma^q=1$ on $S_n$ and $z^q=1$. It follows that $D_n$ is the
rank of multiplication by $C_n$ on $S_n$. Each summand has image of
dimension at most $q^4$, since the norm identifies the cosets of the order-$q$
subgroup generated by $z^{-1}T_w$. Hence a sum with $r$ terms costs at most
$rq^4$ in rank. All uses of continuity below are at fixed finite levels.

\section{Simultaneous control of all large levels}
The new term at stage $i$ will contain a central factor $1-h_1^{p^{i-1}}$.
Its projection at every earlier stage is zero. At level $n\ge i$, its exact
cost in isolation, divided by $q^4$, is $1-p^{i-1}/q$. The small loss from
combining many terms has to be controlled uniformly, including at $p=2$.

Enumerate points $w(j)\in\mathbf N^2$ for $j=0,1,\ldots$ by separating
the even and odd base-$p$ digits of $j$ into the first and second coordinates,
respectively (starting with digit zero). Thus $w(0)=0$. Congruence of both
coordinates modulo $p^k$ is equivalent to congruence of indices modulo $p^{2k}$.
At every stage take new points in this fixed order without omissions.
\begin{lem}\label{grid}
At level $n$, use the first $M$ points, with $4bM\le q/2$.
Take coefficient $1$ at $0$, and at each of the other points take
$1-h_1^{l_j}$ where $l_j=p^{i_j-1}$ with $1\le i_j\le n$.
Write $l_0=0$ as a convention for the unmasked first point.
Then the corresponding sum $\delta$ satisfies
\[
 0\le \frac1q\sum_{j<M}(1-l_j/q)-\frac{D_n(\delta)}{q^5}
       \le 4b(M/q)^2 .
\]
Inserting one more masked summand changes the normalized rank by at most $1/q$.
\end{lem}
\begin{proof}
Work over
\[
 A=\F_p[u_1,u_2,h_1,h_2]/(u_i^q-1,h_i^q-1:i=1,2),
 \qquad S_n=A[z]/(z^q-1).
\]
Write $w=w(j)$, $f_w=\delta_w$. For $F\in A[Z]$,
$F(z)N(z^{-1}T_w)=F(T_w)N(z^{-1}T_w)$. The map
$a\mapsto a N(z^{-1}T_w)$ is injective on $A$ by its constant coefficient.
The individual image therefore has dimension $(q-l_j)q^3$ since
$f_w=-(h_1-1)^{l_j}$ for $j>0$. Subadditivity gives the upper bound on
rank and the one-term assertion.

Let $P_w(Z)=\prod_{v\ne w}(Z-T_v)$ over these $M$ points.
With $C=C_n$, the map
\[
   (a_w)_w\longmapsto C\sum_w a_wP_w(z),\qquad a_w\in A,
\]
has kernel contained in the direct sum of the annihilators in $A$ of
$f_w P_w(T_w)^2$. Indeed multiply by $P_w(z)$ once more, which kills
all terms except the indicated one, and cancel the units and the injective
norm map. The square is essential for this argument.

In the formal variables $h_i-1$, each difference $T_w-T_v$ has first
nonzero homogeneous degree $b p^{\nu(w-v)}$, where $\nu$ is the minimum
of the two coordinate valuations, with $v_p(0)=+\infty$. Take out the
common Frobenius power to obtain a nonzero linear initial form before
raising to that power. For a fixed point there are at most
$\lfloor(M-1)/p^{2k}\rfloor$ other points congruent modulo $p^k$,
by the digit rule. The order $e_w$ of $P_w(T_w)$ before truncation satisfies
\[
 e_w\le b(M-1)\left(1+\sum_{k\ge1}(p^k-p^{k-1})p^{-2k}\right)
   =b(M-1)(1+1/p).
\]
Here initial forms multiply in a polynomial domain. Order monomials by
increasing total degree and then lexicographically. If the first term
of $P_w(T_w)^2$ has exponents $\alpha,\beta$, then
$\alpha+\beta=2e_w\le4bM\le q/2$. It survives the extra shift by $l_j\le q/2$
in the first variable, since $2e_w<q/2$.
Multiplying by the monomials keeping this term inside the box gives
distinct first terms after truncation. The rank contributed by this
annihilator bound is at least
\[
 q^2(q-l_j-\alpha)(q-\beta)
 \ \ge\ (q-l_j)q^3-4bM q^3 .
\]
Sum over the $M$ indices and divide by $q^5$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{main}]
Put $\tau=1/(65536b)$ and take $n_0$ with $p^{-n_0}\le\tau/128$.
Start with $1$. At every level $n\ge n_0$ add $s_n$ terms on the next
unused points, each with central factor $1-h_1^{p^{n-1}}$. We allow
$0\le s_n\le\lceil3\tau p^n\rceil$. Put $s_i=0$ for earlier levels.
Ignoring the initial $1$, the sum of the normalized individual ranks is
\[
 R_n=\sum_{j\ge0} \frac{s_{n-j}}{p^{n-j}}\,
                         p^{-j}(1-p^{-j-1}).
\]
For any partial choice at the current stage, $M=1+\sum_{i\le n}s_i$
satisfies $M/q\le 9\tau$, since each $s_i\le4\tau p^i$.
In particular $4bM\le q/2$. Lemma~\ref{grid} gives
\[
 R_n+1/q-\tau/128\ \le\ D_n/q^5\ \le\ R_n+1/q
\]
because $4b(9\tau)^2\le\tau/128$.
The generating function of the scalar weights in $R_n$ is
$(1-1/p)/((1-Z/p)(1-Z/p^2))$. Consequently
\begin{equation}\label{feedback}
 R_n=(p^{-1}+p^{-2})R_{n-1}-p^{-3}R_{n-2}
                        +(1-1/p)s_n/p^n .
\end{equation}
Assume the preceding stages have hit their targets with error at most
$p^{-i}$ at stage $i$. Then $R_{n-1}\le 9\tau/8+\tau/128$, also valid
before the first stage. At $s_n=0$ the normalized rank is at most
\[
 (3/4)(9\tau/8+\tau/128)+\tau/128 <\tau ,
\]
using $R_{n-2}\ge0$. At the maximum allowed $s_n$, the defining positive
sum gives $R_n\ge3\tau/2$, hence the normalized rank exceeds $9\tau/8$.
Stop at the first crossing of $t_n$. The one-term bound gives error at
most $1/q$ without any monotonicity assumption. Each later mask vanishes
on this quotient. The sums converge with integral coefficients by stabilization
on every finite quotient of $H$, and their augmentation stays one.
This proves simultaneous interpolation. Section 2 gives the other assertions.
\end{proof}

\begin{cor}\label{many}
Every real number in $2-I_p$ occurs as the limit of $m_n/q^5$, with
error $O(q^{-1})$, including irrational limits. Every nonempty closed
subset of $2-I_p$ occurs as the exact accumulation set. One can also arrange
absence of a Ces\`aro limit and of a limit on every infinite arithmetic
progression, with the whole interval as accumulation set on each progression.
\end{cor}
\begin{proof}
Prescribe a constant or a sequence dense with infinite repetitions in
the indicated closed set, under the map $t\mapsto 2-t$. For the last assertion,
use consecutive constant blocks of targets, each longer than the square
of its starting index, visiting a countable dense subset of $I_p$ including
both endpoints with infinite repetitions. Each sufficiently long block
meets every residue class of a fixed modulus. The endpoint blocks force
two different limits for subsequences of the averages.
\end{proof}

\section{What survives after localization}
Write $K=\operatorname{Frac}(S)$ and $K_0=\operatorname{Frac}(R)$.
Over either field consider vector spaces with their invertible $\sigma$-semilinear
operators.
\begin{lem}\label{lattices}
If two modular actions are isomorphic over $K$ then
$|D_n(\delta)-D_n(\delta')|=O(q^4)$. Here the split triangular module
$\delta'=0$ is allowed, with $D_n(0)=0$.
\end{lem}
\begin{proof}
Identify the two free $S$-lattices $E,E'$ inside their common generic
space. Their intersection $J$ is stable under the group and each quotient
$E/J,E'/J$ is a finite type torsion $S$-module. For either inclusion
$J\hookrightarrow E$, reduction modulo
$I=(X_1^q,\ldots,X_5^q)$ in the five augmentation variables has kernel and
cokernel of dimension $O(q^4)$. To see this choose a nonzero $s\in S$ with
$sE\subset J$. Both compositions with $E\to J$ given by multiplication
by $s$ are multiplication by $s$. The cokernel is bounded by two copies of
$S/(I,s)$, and the kernel by the nullity of $s$ on $J/IJ$, which equals
its cokernel dimension and is bounded by a fixed number of such copies.
The first monomial of $s$ leaves only $O(q^4)$ positions outside its
multiples in the box. The maps of reductions from
$J$ commute with $\gamma^q-1$. Passing to cokernels of that operator changes
dimensions across each map by at most the sum of its kernel and cokernel
dimensions, by factoring through its image.
\end{proof}

\begin{lem}\label{hom}
Suppose that neither $D_n(\delta)$ nor $D_n(\delta')$ is $O(q^4)$ and
their difference is not $O(q^4)$. Then every morphism between the two
semilinear spaces over $K_0$ is zero.
\end{lem}
\begin{proof}
The rank-one objects of multipliers $1,z$ over $K$ have no morphisms
between them in either direction. Indeed for the $(h_1-1,h_2-1)$-adic
order the initial form of $\sigma(f)$ equals that of $f$, also for
fractions since the graded ring is a domain. Neither $\sigma(f)=zf$
nor $\sigma(f)=z^{-1}f$ can hold for nonzero $f$. By Lemma~\ref{lattices}
neither extension splits over $K$ and they are not isomorphic.
A nonzero map between these extensions must be invertible. Its lower
left entry is zero by the rank-one observation. If it kills the subobject,
it factors through the quotient and either splits the target or is zero.
If it induces zero on the quotient, it likewise splits the source or is zero.

Now take a nonzero intertwiner over $K_0$ and multiply by a power of $p$
to make the minimum entry valuation at the prime $(p)$ zero. The residue
field of $R_{(p)}$ is $K$. The automorphism preserves this valuation and
the action matrices reduce to the ones just considered. Reduction gives a
nonzero intertwiner, a contradiction.
\end{proof}

On $R$-finite modules the kernel of passage to $K_0$ consists of
pseudo-null modules by \cite[Lemma 3.1]{HS}, applied to the closed normal
$H$ with quotient $\Z_p$ (here even $[G,G]\subset H^p$).
Thus an isomorphism in the Serre quotient would induce a generic
isomorphism. The submodules and quotients used in representing such an
isomorphism remain $R$-finite.

\paragraph{Natural boundary.}
If a bounded sequence $a_n$ has a subsequence
$n_j$ with $a_{n_j}\to A\ne0$ and $a_{n_j-k}\to0$ for each fixed $k>0$,
then $\sum a_n Z^n$ has the unit circle as natural boundary.
Indeed pass to a subsequence for which every translate $a_{n_j+k}$
converges to $b_k$, $k\in\Z$, extending by zero at negative indices.
On a purported arc of continuation the boundary distribution of the
series is smooth, so its product with $\exp(-in_j\theta)$ tends to zero
there in distributions by integration by parts. On the whole circle it
tends to $\sum b_k\exp(ik\theta)$, by absolute summability of Fourier
coefficients of smooth tests. This last distribution has only nonnegative
frequencies. Its Cauchy transform, pairing with
$(1-Ze^{-i\theta})^{-1}$ with normalized circle measure, equals
$\sum_{k\ge0}b_k Z^k$ inside and zero outside. Vanishing on the arc
allows a smooth cutoff away from a smaller arc, so the transform extends
across it. This forces $b_0=0$, impossible.

Use the blocks of Corollary~\ref{many}. Subtract the constant $\tau$
from $D_n/q^5$ and use the first index of a block at $9\tau/8$ immediately
following a block at $\tau$ as $n_j$. Include infinitely many such pairs.
The preceding criterion applies with $A=\tau/8$. Restoring the constant
adds only a rational function, which cannot remove a natural boundary.
The same argument applies to $m_n/q^5$. Scaling gives the stated radius.
For a continuum of distinct examples intersperse extra blocks, in common
positions, with a fixed target $t\in I_p$ depending on the example.
Different $t$ give differences of order $q^5$ there. Lemma~\ref{hom}
and Section 2 prove Theorem~\ref{det}.

In fact for \emph{each} fixed $t\in I_p$ there are continuum many
pairwise orthogonal examples with $D_n/q^5\to t$. Choose a sign pointing
into the interval and prescribe $t\pm x p^{-n/2}$, for continuum many
distinct sufficiently small positive $x$. Differences of order $q^{9/2}$
suffice for Lemma~\ref{hom}. Here the convergence error need not be $O(q^{-1})$.

\section{A canonical tower of a finitely presented pro-p group}
This application is unconditional. All homomorphisms, abelianizations and
presentations in this section are in the pro-$p$ category.
For a finite abelian $p$-group $T$ define
$\rho_j(T)=\dim_{\F_p}(p^{j-1}T/p^jT)$, the number of its cyclic factors
of order at least $p^j$.

\begin{thm}\label{canonical}
Fix an integer $k\ge0$. There are finitely presented pro-$p$ groups
$\Pi_d$ with split epimorphisms $\pi_d:\Pi_d\to G$ whose kernels are
the intersections of the kernels of \emph{all} homomorphisms to $G$.
For every open $U\le G$ write $T_d(U)$ for the torsion of
$\pi_d^{-1}(U)^{\rm ab}$. The free rank, $|T_d(U)|$, and
$\rho_j(T_d(U))$ for $1\le j\le k$ are independent of $d$.
The tower $\pi_d^{-1}(G_n)$ is intrinsic to the unmarked group.
For $n\ge1$, writing $e_n=n+v_p(b)$, we have
\begin{align*}
 \log_p|T_d(G_n)|&=k q^6+2e_n(q^5+1),\\
 \rho_{k+1}(T_d(G_n))&=2\,\mathbf 1_{e_n\ge k+1}+2q^5-D_n(\delta).
\end{align*}
Thus at any chosen first varying elementary-divisor layer one has the
full interpolation of Theorem~\ref{main}. There are continuum many
pairwise nonisomorphic groups even for a fixed limiting normalized
value in $2-I_p$. For $k=0$ their mod-$p$ first Betti numbers at the
standard levels equal $6+2q^5-D_n$.
\end{thm}

\begin{proof}
Start with the free pro-$p$ product of $G$ and a copy of $\Z_p$ on $x$.
The kernel of the retraction killing $x$ has abelianization freely generated
as a compact left $\La$-module by the image of $x$. Indeed its conjugates
by $G$ generate the kernel, and the homomorphism to $\La\rtimes G$ taking
$x$ to $1$ in the additive module and fixing $G$ provides the inverse
to the resulting surjection. Impose a lift of $p^k B_d$ as one relator in
this kernel. The quotient $\Pi_d$ is finitely presented since the commutation
rules in $H$ and the five conjugation rules give a finite pro-$p$ presentation
of $G$ by collection into $H\langle\gamma\rangle$. If $J=\ker\pi_d$, the
closed conjugates of the new relation give
$J^{\rm ab}=\La/\La p^k B_d$. By the splitting,
\[
 \pi_d^{-1}(U)^{\rm ab}\simeq U^{\rm ab}\oplus
 A_d(U),\qquad
 A_d(U)=\cok\big(p^kB_d:\Z_p[U\backslash G]\to\Z_p[U\backslash G]\big).
\]
The indicated operator acts on the right. Its determinant is nonzero and
independent of $d$ by Section 2, so the second summand is finite.
For $j\le k$ it contributes $[G:U]$ to $\rho_j$. Multiplication by $p^k$
identifies $p^k A_d(U)$ with the cokernel for $B_d$, by cancellation in
the ambient free lattice. Hence its next layer has dimension
$\dim_{\F_p}(M_\delta)_U$.

For $U=G_n$ the abelianization of $U$ is
$\Z_p^4\oplus(\Z_p/bq\Z_p)^2$ by the two commutator rules.
Each of $\gamma,\gamma z^{-1}$ acts on $G_n\backslash G$ with $q^5$
cycles of length $q$. Each cycle contributes $v_p(a^q-1)=e_n$ for
$n\ge1$, by the binomial expansion (at two start with $3^2-1$).
This proves both formulas.

Finally every homomorphism $\Pi_d\to G$ sends $J$ into
$\langle h_1,h_2\rangle$: the quotient by these two generators is free
abelian pro-$p$ and the image of $J$ in $\Pi_d^{\rm ab}$ is the finite
group $A_d(G)$. As $\langle h_1,h_2\rangle$ is central and torsion-free,
the restriction to $J$ factors through the finite group
$(J^{\rm ab})_G=A_d(G)$ and vanishes. Since $\pi_d$ itself is a
homomorphism to $G$, this characterizes $J$. Any isomorphism therefore
preserves the inverse images of the characteristic power subgroups of $G$.
The distinct profiles in the last paragraph of Section 4 give the
nonisomorphism assertion.
\end{proof}

The extra relator is a pro-$p$ word. No finite abstract presentation with
these towers is asserted. In a second direction one can take the relation
$\overline B_d$ inside the principal congruence subgroup of
$\mathrm{SL}_5(\Z_p)$ at level $b$. The matrices
$I+bE_{12},I+bE_{2,i+2},I+bE_{1,i+2},I+bE_{15}$ for
$\gamma,u_i,h_i,z$ embed $G$ with exactly the power filtration.
On the level-$bq$ quotient, right multiplication becomes $q^{24-6}$
copies by decomposition into cosets. Thus for the resulting cyclic
module the normalized dimension with divisor $q^{23}$ is exactly
$m_n/q^5$ (see \cite[Section 6]{growth} for the filtration argument).

\section{Conditional arithmetic applications}\label{arith}
No arithmetic realization is part of the unconditional results. The first two results of this section assume \cite[Theorem B and its corollary]{wan}.
We state the precise input. In characteristic two a square presentation $B$
over the integral completed group algebra of a countably based pro-$2$ group
is admissible if all finite normal specializations are rationally invertible.
For a compatible base one obtains a geometric Galois tower, totally ramified
at just one rational point. For each open subgroup $U$, the rational degree-zero
class group's $2$-part is the cokernel of $2B_U$ on copies of
$\Z_2[U\backslash G]$. The norm limit is the corresponding cokernel over
$\La$. The compatibility condition is equality of the augmentation image with
that of $(1-\Phi)/2$ on the base Tate lattice. The corollary supplies a
base for one such image. A compact family with fixed base and this same
image admits common upper ramification filtrations on finite normal quotients.

\begin{thm}[Conditional on the preceding input]\label{curves}
Take $p=2$. There is a common base curve over $\F_2$ and a family of such
$G$-towers indexed by the units $d$ above, with common ramification data.
Write $A_{d,U}$ for the $2$-primary group just described,
$X_d$ for its norm limit and $r_4(A)=\dim_{\F_2}2A/4A$.
For every open $U$ the orders $|A_{d,U}|$ are independent of $d$.
On standard layers, for $n\ge1$,
\[
 \log_2|A_{d,G_n}|=q^6+2(n+2)q^5,\qquad
 r_4(A_{d,G_n})=2q^5-D_n(\delta).
\]
The $2$-rank is $q^6$. All these towers have the same localized
presentation class $[2B_d]$ after inverting $2$ and the two linear factors.
There are continuum many distinct $X_d$ modulo pseudo-null modules
even with these data fixed. They can satisfy all the oscillation conclusions
of Theorem~\ref{det} and Corollary~\ref{many}. The family also contains a tower
with normalized $4$-rank tending to $2$.
\end{thm}
\begin{proof}
The augmentation of $B_d$ is $4$, and the family is compact by continuity
of inversion in the group of units. Apply the input first to one $d$ and
then to the entire family, with one finite pole in the base construction.
For a permutation $P$ with cycle lengths $l_i$, the determinant of
$P-3$ is, up to sign, $\prod_i(3^{l_i}-1)$. Apply this to the permutations
given by $\gamma$ and $\gamma z^{-1}$, factoring the unit $z$ out of the
second factor of $B_d$. Conjugation by $d$ does not affect the determinant,
including on nonnormal coset sets. This verifies admissibility and proves
the order assertion for all $U$. At $G_n$ each permutation has $q^5$
cycles of length $q$ and $v_2(3^q-1)=n+2$ for $n\ge1$, by successive
squaring. At the base, $v_2(|A_{d,G}|)=3$. This computation concerns valuations
of class numbers, not the odd parts.

Multiplication by $2$ identifies the double of the cokernel of $2B_d$
with the cokernel of $B_d$, since the ambient lattice has no $2$-torsion.
This applies at every finite layer and to the limit. Reduction modulo $2$
now gives precisely $M_\delta$ and its coinvariants for the $4$-rank.
Moreover $2X_d\simeq L_d$. Taking the image of multiplication by $2$
commutes with the exact Serre quotient functor. Thus Theorem~\ref{det}
separates the indicated $X_d$. The last claim follows by taking $d=1$.
\end{proof}

\begin{cor}[Any fixed number of initial layers, conditional]\label{deeper}
For each $k\ge1$ one can fix a base depending on $k$ and keep the entire
system $A_{d,U}/2^k A_{d,U}$ constant, including norm, pullback and
conjugation maps, while varying $\rho_{k+1}$ as in Theorem~\ref{main}.
For $n\ge1$ the class-number valuation is $kq^6+2(n+2)q^5$.
\end{cor}
\begin{proof}
Apply the same input to $2^{k-1}B_d$. Its augmentation image is
$2^{k+1}\Z_2$ for every $d$. The resulting cokernel of $2^k B_d$
reduces modulo $2^k$ to $(\Z/2^k)[U\backslash G]$. By the functorial
assertion of \cite[Theorem B, (3)]{wan} the maps in this system are the
coset projections, transfers and conjugations. Cancelling $2^k$ as in
Theorem~\ref{canonical} gives $\rho_{k+1}(A_{d,G_n})=2q^5-D_n$.
The determinant calculation is unchanged except for the scalar power of $2$.
\end{proof}

\paragraph{The ordinary $3$-rank.}
Independently assume \cite[Theorem A and Corollary B]{first}.
For $p=3$, right multiplication by $\overline B_d$ has augmentation zero,
so the scalar case over $y^3-y=t+1/t$ over $\F_3$ applies. It supplies
the same one-point ramification arrangement and, writing $\pi=\zeta_3-1$,
the two successive $\pi$-layers of dimensions $q^6$ and $m_n(\delta)$.
Since $(3)=(\pi^2)$ the rational degree-zero class group's $3$-rank is
$q^6+2q^5-D_n(\delta)$. This application does not assert agreement of
class-number valuations. The natural boundary for the correction term
is understood after subtracting $q^6$.

\paragraph{Scope.}
The characteristic class in this paper belongs to an algebraic presentation.
We do not identify it with an arithmetic zeta element. In particular,
the results concern neither the existence assertion of Parts I and IV of
\cite{v3}, the odd finite-layer ETNC in Part I, nor the simultaneous kernel
for open centre in Part II. The group here has non-open centre.
The earlier periodicity theorem for integral Artin kernels of the finite
quotients of a fixed group concerns a different functor. Here the group
stays fixed and the integral module varies.

\smallskip\noindent AI tools used: ChatGPT
\end{document}